\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A sharp integral test for the Nevanlinna remainder in the plane},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\,d}
\newcommand{\T}{T(r,f)}
\title{A sharp integral test for the Nevanlinna\\remainder in the plane}
\author{Christopher D. Long}
\date{24 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
Let $h$ be a positive nondecreasing function tending to infinity.
For every nonconstant meromorphic function in the plane the integrated
counting function differs from the Nevanlinna characteristic $T$ by
$o(h(T))$ outside a set of values of logarithmic capacity zero if and
only if $\int_1^\infty h(t)^{-2}\,dt$ converges. In the divergent case
we construct a single function for which the absolute error divided by
$h(T)$ is unbounded at every point of a compact set of positive capacity.
This answers the quantitative question in Problem 1.2 of Hayman and Lingham.
\end{abstract}

\section{Statement}
Write $T=m(r,\infty,f)+N(r,\infty,f)$ in the usual plane normalization. For finite $a$ write
\[m(r,a)=\int_0^{2\pi}\log^+(1/|f(re^{i\theta})-a|)\,d\theta/(2\pi).\]
The estimate (1.3) in Hayman and Lingham \cite[Problem 1.2]{HL}
bounds $T-N(r,a,f)$ by $O(T^{1/2+\epsilon})$ for every fixed
$\epsilon>0$ outside a polar set of values. How far can the exponent
be lowered, and what happens at $1/2$?

This question differs from prescribing values of positive Valiron
deficiency, for which the error can be comparable to $T$ itself.
Hayman \cite[Theorem~1]{Hayman} realized prescribed polar $F_\sigma$ sets as
subsets of that exceptional set for entire functions. For the
classical upper estimates and the disc constructions of Hayman
\cite{H82} and Fern\'andez \cite{F84}, see Drasin
\cite[pp.~333--334]{Drasin}. Our concern is the converse for arbitrary
gauges in the plane. The construction must reach arbitrarily large
radii while keeping the characteristic small enough on the selected
circles.

\begin{theorem}
Let $h:[1,\infty)\to(0,\infty)$ be nondecreasing and tend to infinity.
If
\begin{equation}\label{test}
 \int_1^\infty \frac{dt}{h(t)^2}<\infty ,
\end{equation}
then for every nonconstant plane meromorphic function,
\[
 N(r,a,f)=T(r,f)+o(h(T(r,f))) \quad(r\to\infty)
\]
outside a set of finite values $a$ (depending on $f,h$) of logarithmic capacity zero, with no exceptional
radii. The value $\infty$ can be added to the exceptional set. If the integral diverges, there are a plane meromorphic function $f$
and a compact $K\subset[0,1]$ of positive logarithmic capacity such that
\[
 \limsup_{r\to\infty}\frac{\T-N(r,a,f)}{h(\T)}=+\infty
 \qquad(a\in K).
\]
\end{theorem}

In particular, $h(t)=\sqrt{t}(\log t)^\alpha$ for large $t$ works exactly
for $\alpha>1/2$. At equality even a big-$O$ bound fails in general.
The theorem concerns arbitrary meromorphic functions. No finite order or
entire-function assertion is made for the lower example.

\section{The convergent integral}
By the first main theorem \cite{MF} $m(r,a)=T(r,f)-N(r,a,f)+O_a(1)$.
It is enough to consider finite $a$. Let $\mu$ be any compactly supported
probability measure with bounded positive logarithmic potential,
$\sup_w\int\log^+(1/|w-a|)\dd\mu(a)=B<\infty$.
Then $\int m(r,a)\dd\mu(a)\le B$ for every $r$ by Tonelli.
For $b$ large put $t=2^b$ and $H=h(t)$. Subdivide $[t,2t]$ into
at most $1+t/(\epsilon H)$ intervals of length at most $\epsilon H$
for fixed $\epsilon>0$. At each left endpoint choose the first radius
where $T$ reaches it. For fixed $r$ the proximity is a Borel function of $a$ by integration.
The measure of the set where $m$ exceeds $\epsilon H$
at any of these radii is at most
\[
 B\left(\frac1{\epsilon H}+\frac{t}{\epsilon^2 H^2}\right).
\]
The sum over $b$ converges. Indeed the integral on $[t,2t]$ lies
between $t/h(2t)^2$ and $t/h(t)^2$, and Cauchy--Schwarz bounds
$\sum_b1/H$ using $\sum_b t/H^2$ and $\sum_b1/t$.

Let $E$ be the union over $\epsilon=1/n$, $n\ge1$, of the corresponding
limsup sets over $b$. This Borel set is independent of $\mu$ and has
$\mu(E)=0$ by Borel--Cantelli. If $a\notin E$ and $T(r,f)$ lies in
a given subinterval with left sample radius $s$, then $s\le r$.
Monotonicity of $N$ for large radii gives, eventually for each $\epsilon$,
\[
 m(r,a)\le m(s,a)+T(r,f)-T(s,f)+O_a(1)
 \le 2\epsilon h(T(r,f))+O_a(1).
\]
This argument permits jumps of $h$. The conclusion follows by letting
$n$ tend to infinity.

For completeness, if $E$ had positive logarithmic capacity it would
contain a compact subset carrying a probability $\nu$ of finite energy
\cite[Ch.~5]{Ran}. Its positive logarithmic potential $U$ is finite
$\nu$-almost everywhere by compactness and lower semicontinuous by
Fatou's lemma. Restrict $\nu$ to a compact set $A=\{U\le M\}\cap
\operatorname{supp}\nu$ of positive mass and normalize. The resulting
potential is bounded on $A$ by $M/\nu(A)$. For $w$ outside $A$ and
$p$ a nearest point in $A$, $|p-a|\le2|w-a|$ for $a\in A$, so the
bound increases by at most $\log 2$ off $A$. This contradicts
$\mu(E)=0$ for every such probability.

\section{Circles with prescribed values}
Use the divergent half of the dyadic comparison,
$\sum_b 2^b/h(2^b)^2=\infty$. We may replace $h(t)$ by
$\max(h(t),\sqrt t)$, since truncating each summand at one preserves
divergence. Use this larger gauge below. An unbounded positive ratio for
the larger gauge implies the same for the original one. A \emph{group} is a finite
sequence of consecutive dyadic indices $b$ chosen far enough out.
Within group $j\ge1$ and at index $b$ put
\[
 t=2^b,\qquad L=jh(t),\qquad M_b=\left\lfloor\frac{t}{32L}\right\rfloor.
\]
Use $M_b$ circles each with parameter $L$. The sum of their weights $1/L$
can be made arbitrarily large in each group, however late it starts.
Indeed $\sum_b t/(32 L^2)$ diverges for fixed $j$ and
$\sum_b1/L<\infty$. Empty indices are simply skipped.

We detail the construction, initially leaving a target $a_i\in[0,1]$
unspecified for each circle, numbered $i=1,2,\ldots$ in increasing order.
Let $x_0=0$, $D_0=0$, $f_0=2$. Set $y_i=x_{i-1}+1$ at the first circle
of each group and $y_i=x_{i-1}$ otherwise. Choose an integer
$n_i\ge\max(1,D_{i-1})$ and set
\[
 \begin{aligned}
 u_i&=y_i+2L_i/n_i,& x_i&=y_i+4L_i/n_i,\\
 D_i&=D_{i-1}+n_i,& W_i(z)&=(ze^{-u_i})^{n_i},\\
 f_i(z)&=\frac{f_{i-1}(z)+a_i W_i(z)}{1+W_i(z)}.
 \end{aligned}
\]
All $L_i\ge10$ and $L_i$ are nondecreasing. The unit gaps ensure
$x_i\to\infty$. Write $r_i=e^{x_i}$. In the exterior $|z|\ge r_i$,
$|W_i|\ge e^{2L_i}$. Induction gives $|f_i|\le2$ there and
$|f_i-a_i|\le 3/(e^{2L_i}-1)$. In the interior $|z|\le r_{i-1}$,
$|W_i|\le e^{-2L_i}$.

For clarity, $\sum_i e^{-2L_i}$ converges and for a circle at index $b$
\[
 \sum_{\ell\ge i} e^{-2L_\ell}
 \le e^{-L_i}\sum_{c\ge b}2^c\exp(-2^{c/2}) .
\]
Here the dyadic indices of different groups are disjoint. Start far
enough out that the last sum is below $1/100$. On every compact disc
the tail maps $v\mapsto (v+a_iW_i)/(1+W_i)$ compose to an affine map
with holomorphic coefficients and nowhere zero linear coefficient,
since the factors $(1+W_i)^{-1}$ differ from one by at most
$2e^{-2L_i}$ there for late $i$, and the translation terms have the
same bound. In particular later steps introduce no poles in the disc. Thus the limit $f$ is
meromorphic. On $|z|=r_i$ the later steps change the value by at most
$8\sum_{\ell>i}e^{-2L_\ell}$, since a step starting with $|v|\le3$ changes it by at most
$4|W_\ell|/(1-|W_\ell|)$. The total bound is below $1$,
so induction from $|f_i|\le2$ justifies this hypothesis.
Consequently
\begin{equation}\label{hit}
 \max_{|z|=r_i}|f(z)-a_i|\le e^{-L_i},\qquad
 m(r_i,\infty,f)\le\log 2.
\end{equation}
In particular $f(0)=2$ and $f$ is nonconstant.

The poles up to this circle are charged to the denominator factors,
giving
\[
 N(r_i,\infty,f)\le P_i:=\sum_{\ell\le i}n_\ell(x_i-u_\ell).
\]
Cancellations can only decrease this count. With $P_0=0$,
\[
 P_i-P_{i-1}=D_{i-1}(y_i-x_{i-1})+
       4L_iD_{i-1}/n_i+2L_i.
\]
Thus the increase is at most
$D_{i-1}(y_i-x_{i-1})+6L_i$, since $D_{i-1}\le n_i$.
Before group $j$, choose its first dyadic index $b_0$ so large that
$P_{\rm old}+D_{\rm old}+\log 2\le 2^{b_0}/4$, using the data at
the last preceding circle. Up to index $b$ of this group the nongap
charges total at most $6\sum_{c=b_0}^b 2^c/32< 3\cdot 2^b/8$.
Thus
\begin{equation}\label{cost}
 T(r_i,f)\le 2^b,\qquad
 |a-a_i|\le e^{-L_i}\quad\Longrightarrow\quad
 m(r_i,a)\ge L_i-\log 2\ge jh(T(r_i,f))-\log 2
\end{equation}
for all sufficiently late circles. The estimates hold independently of
the targets and of how many dyadic indices each finite group uses.

\section{A compact set of targets}
We give the details because the divergent integral may diverge
arbitrarily slowly. Start with $[0,1]$ of mass one. At generation $j$
assign to each interval $I$ from the preceding generation a separate
finite collection of circles in group $j$ with
\[
 2^j\le S_I=\sum_{i\ {\rm assigned\ to}\ I}L_i^{-1}\le 2^j+1.
\]
This is possible by taking circles consecutively until the threshold
is reached, finishing the last dyadic index with arbitrary unused targets.
There are finitely many parents. The starting index of the group can
be chosen so large that $e^{-L_i}\le |I|/(2(2^j+1)L_i)$ for every
parent and every new circle.

Partition each $I$ consecutively into cells of relative lengths
$p_i=1/(S_I L_i)$. Let $a_i$ be the midpoint of its cell and take the
closed concentric interval $I_i$ of length $e^{-L_i}$ as child,
with mass $\mu(I_i)=p_i\mu(I)$. Each child lies in the middle half of
its cell. The limiting compact set $K$ carries the resulting probability
measure $\mu$. It is nonatomic since the largest relative mass is at most
$1/2$. For every generation $j$,
\[
 \sum_{I_i\ {\rm at}\ j}\mu(I_i)^2\log(1/|I_i|)
 =\sum_{I\ {\rm at}\ j-1}\frac{\mu(I)^2}{S_I}\le 2^{-j}.
\]

To estimate energy, group two independent points by their last common
interval $I$. For two distinct cells of $I$, the distance between any
two points of their respective children is at least one fourth the
distance between any two points of the corresponding cells. Indeed,
the gap between the cells is unchanged and at least one quarter of
each cell length separates the children from the facing boundaries.
Averaging over uniform points of the cells, and using the cell weights,
bounds the contribution of pairs separating at $I$ by
\[
 \mu(I)^2\left(\log 4+\log(1/|I|)+
 \int_0^1\!\int_0^1\log(1/|x-y|)\,dx\,dy\right).
\]
The integral is $3/2$. The sum is finite by the preceding estimate,
since $\log(1/|I|)\ge 1$ off the root. Hence $K$ has positive
logarithmic capacity. Every $a\in K$ meets \eqref{cost} at least once
in each group. The first main theorem proves the divergent assertion.
\hfill$\square$

\paragraph{Acknowledgment.} ChatGPT generated the argument and most of
the text and assisted with checking the proof and references.

\end{document}